\documentclass[12pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=5.58in,textheight=8.11in,centering,headheight=15pt,headsep=19pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{15,66,88}
\definecolor{citeink}{RGB}{12,89,91}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=citeink,urlcolor=citeink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Additive torsion of every order in the Grothendieck ring of varieties in positive characteristic},pdfauthor={},pdfsubject={Algebraic geometry and arithmetic of ordinary elliptic curves},pdfkeywords={Grothendieck ring, positive characteristic, additive torsion, numerical motives}}
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\A}{\mathbb A}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\Lef}{\mathbb L}
\newcommand{\OO}{\mathcal O}
\newcommand{\pa}{\mathfrak p}
\newcommand{\qa}{\mathfrak q}
\newcommand{\ra}{\mathfrak r}
\newcommand{\la}{\lambda}
\newcommand{\one}{\mathbf 1}
\newcommand{\Dets}{\mathcal D}

\newcommand{\num}{\mathrm{num}}

\newcommand{\Zp}{\Z[1/p]}
\newcommand{\cdim}{\mathcal F}
\newcommand{\ttt}{t^{-1}}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Chow}{Chow}
\DeclareMathOperator{\DM}{DM}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\SL}{SL}

\DeclareMathOperator{\ord}{ord}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\string:#1}}
\allowdisplaybreaks[2]
\title[Additive torsion in positive characteristic]{Additive torsion of every order in the\\ Grothendieck ring of varieties\\ in positive characteristic}
\date{}
\begin{document}
\begin{abstract}
Over every field of positive characteristic the Grothendieck ring of varieties contains a square-zero ideal with elements of every finite additive order, including powers of the characteristic. We construct countably many independent examples of each order over the prime field which retain these properties after every extension of scalars. Over a given field the multiplicities can be made maximal, in each positive layer of the affine-line filtration as well as after localization and dimension completion. Each finite-order generator can be represented by a difference of smooth projective rational varieties. The completed ring also contains a square-zero ideal of maximal free abelian rank.

The upper bounds come from translations on ordinary abelian surfaces. For lower bounds we take determinant classes of integral numerical correspondences with the characteristic inverted. Two simultaneous norm equations produce an ideal class of prescribed order independent of a prime above the characteristic. This makes the determinant test sensitive even to torsion of characteristic-power order.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

If $d[X]=d[Y]$ in the Grothendieck ring of varieties for a positive integer $d$, can one cancel $d$? Such a failure of cancellation is stronger if the difference has exact order $d$, and stronger still if it survives passage to the dimension completion. The latter passage involves both inverting the affine line and discarding elements invisible in the dimension filtration. In positive characteristic there is a further issue. Many constructions with integral motives require inverting the characteristic $p$. It is then particularly important to distinguish the coefficients of a category from the orders of classes in its split Grothendieck group.

We prove that cancellation fails for every $d>1$ over every field of positive characteristic. The same classes witness failure over all extensions of a given prime field. The examples admit geometric representatives even under a rationality requirement on both varieties.

\subsection{Statements}
Let $k$ be a field of characteristic $p>0$ and write
\[
 R_k=K_0(\Var_k),\qquad \Lef=[\A^1_k],\qquad M_k=R_k[\Lef^{-1}].
\]
We also use
\[
 S_k=M_k[(\Lef^a-1)^{-1}\mid a\ge1],\qquad
 C_k=\widehat{M_k}.
\]
The completion is for the dimension filtration with integral coefficients, specified in Section~\ref{sec:setup}. There are natural maps
\[
 R_k\longrightarrow M_k\longrightarrow S_k\longrightarrow C_k .
\]
Throughout, $t$ acts by multiplication by $\Lef$. Put $\kappa_k=\max(\aleph_0,|k|)$.

\begin{theorem}\label{th:main}
There exist elements $x_{d,i}\in(\Lef)\subset R_k$, for $d\ge2$ and $i$ in a set of cardinality $\kappa_k$, satisfying the following assertions simultaneously.
\begin{enumerate}
\item Each $x_{d,i}$ has additive order $d$. Any two members, including a member paired with itself, have product zero.
\item Each member is a difference $[V^+_{d,i}]-[V^-_{d,i}]$ of smooth projective geometrically integral $k$-rational varieties of the same dimension.
\item The map sending $e_{d,i}$ to $x_{d,i}$ gives injections
\[
 \bigoplus_{d,i}(\Z/d)[t]\,e_{d,i}\lhook\joinrel\longrightarrow R_k,\qquad
 \bigoplus_{d,i}(\Z/d)[t,t^{-1}]\,e_{d,i}
       \lhook\joinrel\longrightarrow M_k,\ S_k,\ C_k
\]
as modules over the indicated scalar polynomial rings with integer coefficients.
\item For each $j\ge1$ the map
\[
 \bigoplus_{d,i}\Z/d\longrightarrow(\Lef^j)/(\Lef^{j+1}),
 \qquad e_{d,i}\longmapsto\Lef^{j-1}x_{d,i}
\]
is injective.
\end{enumerate}
These properties persist for the same family under every field extension of $k$. In particular the countable family constructed for $k=\F_p$ works over all fields of characteristic $p$.
\end{theorem}

The ideal generated by these elements has square zero. An additive relation in the third assertion may use different shifts of the same generator. Thus the theorem also excludes relations that occur only after clearing high powers of $\Lef$.

\begin{theorem}\label{th:completion}
There is a square-zero ideal of $C_k$ containing, as a module over $\Z((t^{-1}))$, a copy of
\[
  \bigoplus_{\gamma<\kappa_k^{\aleph_0}}\left(\Z((t^{-1}))\oplus
              \bigoplus_{d\ge2}(\Z/d)((t^{-1}))\right).
\]
Here a Laurent series in $t^{-1}$ has exponents of $t$ bounded above. The cardinalities of the families in this theorem and in Theorem~\ref{th:main} are maximal in their respective rings, taking the latter family in $R_k$.
\end{theorem}

The coefficients at the top and the bottom of certain integral polynomials serve different purposes. The top coefficient gives the independence in a completion where negative powers can occur indefinitely. The bottom coefficient locates the classes in the successive quotients of the ideal $(\Lef)$. In particular the nonvanishing in one filtration does not have to be inferred from nonvanishing in the other.

\subsection{Previous work}
The additive question appears in Lin, Shinder and Zimmermann \cite[Question 1.2(c)]{LSZ} and Ganz \cite[Question 6.25]{Ganz1}. Poonen \cite{PoonenZero} gave zero divisors using abelian varieties. Borisov \cite{Borisov} showed in characteristic zero that the affine line itself can be a zero divisor. Ganz \cite{Ganz1} constructed nonzero nilpotents in characteristic zero, and in \cite{Ganz2} gave classes of infinite order in the dimension completion. The integral relation between permutation lattices at two primes, its application to tori, and the use of ideal classes to distinguish elliptic factors in a completed ring are fundamental to the present argument.

Becerra and Lupercio \cite{BL} obtain exact additive orders in characteristic zero, with maximal multiplicities in the positive affine-line layers. We use their idea of making both torsion actions on one abelian surface and their fourth-difference identity \cite[Lemma 3.1]{BL}. We include the permutation and difference arguments, since we need them over finite fields with control of the fields of definition. Our results here concern positive characteristic. In particular we do not use a characteristic-zero example and infer that its order survives reduction.

A related problem is whether the difference of two nonisomorphic supersingular elliptic curves has nonzero class in $R_{\overline{\F}_p}$ when such a pair exists \cite[Question 12.4]{Ganz1}. Our construction uses ordinary elliptic curves, and leaves that comparison open. It proves nonreducedness without a stable birational presentation of $R_k$. We require no hypothesis of resolution of singularities over $k$.

\subsection{The arithmetic problem}
Fix $p$ and a desired primary order $\ell^b$. We need an ordinary elliptic curve with Frobenius $\pi$ over $\F_{p^n}$ and with endomorphism ring the full ring of integers $\OO$ of an imaginary quadratic field $K$. In that ring we want an ideal $I$ of suitable order whose class stays of that order in $\Pic(\OO[1/p])$. Furthermore we will have to split some torsion points and transfer back to $\F_p$. The total extension degree must be prime to $\ell$.

The following count, proved in Section~\ref{sec:norms}, isolates the first part of the construction. It may be of independent interest. Compare Yamamoto \cite[Part I]{Yamamoto} on prescribed subgroups of quadratic class groups.

\begin{theorem}\label{th:orders}
Fix a prime $p$ and an integer $m\ge2$. For each sufficiently large integer $n$ there are
\[
                     \gg_{p,m}p^{n/(2m)}
\]
distinct imaginary quadratic fields $K$ of odd discriminant of absolute value at most $4p^n$ in which $p$ splits and there exist a prime $\pa\mid p$ and an integral ideal $I$ with
\[
 \Z/n\oplus\Z/m \ \xrightarrow{\ \sim\ }\
 \langle[\pa],[I]\rangle\subset\Pic(\OO_K),
 \qquad (a,b)\longmapsto a[\pa]+b[I].
\]
One can arrange $\OO_K^\times=\{1,-1\}$. No coprimality between $n$ and $m$ is required.
\end{theorem}

We will use a refinement for $m$ a power of an odd prime $\ell$ and $n\equiv1\bmod 2m$. In this case we can require that $\ell$ be unramified in $K$, which permits an independent cyclotomic condition on the auxiliary primes in the Hilbert class field construction. For $\ell=2$ the relevant fields instead involve both square roots $\sqrt\pi$ and $\sqrt{\bar\pi}$. The distinction accounts for two different transfer arguments.

\subsection{Strategy}
A cyclic string of surfaces $A_j$ indexed by powers of $I$ admits a relation obtained from translations at two auxiliary primes. The relation is multiplied by a polynomial $P(\Lef)$, which we keep in every constructed class. This gives an upper order bound in the ordinary ring. The lower order bound comes from an additive test on $C_k$, after extending the ground field to an algebraic closure. With $E$ the chosen elliptic curve and $A_j$ defined in Section~\ref{sec:curves}, the test satisfies
\[
             \Dets_E([A_j])=(1+t)j[I]\quad
                 \text{in }\Pic(\OO[1/p])[t].
\]
Numerical correspondences retain integral lattices away from $p$. Their determinants are ideal classes, with values in an abelian group that can have $p$-torsion. We never tensor that group with $\Zp$.

A final step, independent of the numerical calculation, converts the resulting classes to differences of smooth projective rational varieties. It uses reciprocity of $P(t)/t$ and the ordinary blowup relation in the ring of varieties. To obtain the maximal family over an uncountable field we insert a variable elliptic factor, prove separation by monodromy, and check integrality even at the prime two.

\section{Conventions and two filtrations}\label{sec:setup}

A variety means a reduced separated scheme of finite type over the indicated field. The ring $R_k$ has generators $[X]$, with
\[
              [X]=[Z]+[X\setminus Z]
\]
for each closed subvariety $Z$. Products and changes of ground field are taken with reduction when necessary. All examples constructed directly below are smooth. Nothing in the arguments requires identifying arbitrary universally homeomorphic varieties.

\subsection{Virtual dimension}
Let $\cdim_d M_k$ be the subgroup generated by the classes $[X]\Lef^{-a}$ with $a\ge0$ and $\dim X-a\le d$. This is an increasing filtration indexed by all integers. The notation $C_k$ refers to the completion in the direction $d\to-\infty$. Since
\[
             \cdim_d M_k\cdot\cdim_e M_k\subseteq\cdim_{d+e}M_k,
\]
multiplication extends to Cauchy sequences. Indeed any Cauchy sequence is bounded above in virtual dimension, by comparing all sufficiently late terms with one of them. We use no separatedness assertion about the original filtration. Every element of $C_k$ can be represented by a sequence from $M_k$.

For an abelian group $B$, write $B((\ttt))$ for the group of formal sums $\sum_{a\le A}b_a t^a$ with $b_a\in B$. Its topology has a basis at zero given by the subgroups of series of degree at most $d$ as $d\to-\infty$. This is a complete separated module over $\Z((\ttt))$. Evaluation $t\mapsto\Lef$ gives a continuous ring homomorphism
\[
                       \Z((\ttt))\longrightarrow C_k .
\]
In particular $\Lef^a-1$ is invertible there for $a>0$, with inverse $\sum_{b\ge1}\Lef^{-ab}$. This explains the map from $S_k$, the localization also used in the study of Grothendieck rings of stacks \cite{Ekedahl}.

\begin{lemma}\label{lem:filtration}
Suppose an additive map $D:R_k\to B[t]$ satisfies
\[
 D(\Lef x)=tD(x),\qquad \deg D([X])\le \dim X+c
\]
for a fixed integer $c$, where the degree of zero is $-\infty$. It induces a continuous additive map $C_k\to B((\ttt))$ commuting with $\Z((\ttt))$-scalars. For $j\ge0$ the coefficient $[t^j]D$ on $R_k$ vanishes on $(\Lef^{j+1})$.
\end{lemma}

\begin{proof}
Define $D(x\Lef^{-a})=t^{-a}D(x)$. Equality of two fractions means that some further power of $\Lef$ kills the difference of their cross products. Its image is killed by a power of $t$, hence zero in $B((\ttt))$. The extension to $M_k$ carries $\cdim_d$ to series of degree at most $d+c$ and so is continuous. Passing to limits gives the assertion on the completion, first for Laurent polynomials and then for their convergent series. The last assertion follows from the absence of negative terms on $R_k$.
\end{proof}

The last condition of the lemma will use effectivity of motives with compact support. An upper bound on degree alone would suffice for continuity, but would give no information about the first nonzero affine-line layer.

\subsection{Additive transfer}
For a finite extension $F/k$ the operation of regarding an $F$-scheme as a $k$-scheme by composition gives an additive map
\[
                \Tr_{F/k}:R_F\longrightarrow R_k .
\]
It respects the scissor relation and commutes with multiplication by classes pulled back from $k$. In particular it commutes with $\Lef$. If $F/k$ is separable and $\Omega$ is algebraically closed over $k$, then
\begin{equation}\label{eq:transfer}
  (\Tr_{F/k}[X])_\Omega=\sum_{\iota:F\hookrightarrow\Omega\ {\rm over}\ k}
                     [X\otimes_{F,\iota}\Omega].
\end{equation}
This follows by decomposing $F\otimes_k\Omega$ into its factors. Neither the left side nor the right side uses restriction of scalars as a representing scheme. For example the dimension of the terms on the right is the dimension of $X$ over $F$.

We will use \eqref{eq:transfer} for finite fields. The operation need not preserve products. We form the annihilating relations before transfer, and arrange the vanishing of pairwise products only after transfer. The latter step is a general consequence of having exact orders of arbitrarily high prime powers.

\section{Two norm equations and independent ideal classes}\label{sec:norms}

We prove Theorem~\ref{th:orders}. Norms and traces in this section are from an imaginary quadratic field to $\Q$. The arithmetic construction has two separate tasks. One concerns the order of the class attached to Frobenius. The other concerns a second class, considered modulo the first. An upper bound for the second order in the full class group would not supply the needed lower bound after localization.

\subsection{Simultaneous norms}
Choose $c$ in $\{1,\ldots,2m\}$ congruent to $n$ modulo $2m$. For $n$ sufficiently large put
\[
       k_0=(n-c)/2,\qquad D=p^{k_0},\qquad b=p^c,\qquad u=Y^m.
\]
Here $k_0$ is a positive multiple of $m$, $b$ lies in a fixed finite set and $Y$ will be a positive integer. Define
\begin{equation}\label{eq:norms}
 A=(b+1)D-u,\quad B=(b-1)D-u,\quad
 \Delta=A^2-4p^n=B^2-4Du .
\end{equation}
For the last identity use $A-B=2D$ and $p^n=bD^2$. Require
\begin{equation}\label{eq:interval}
       (\sqrt b-1)^2D<Y^m<(\sqrt b+1)^2D,
            \qquad \gcd(Y,2p(b-1))=1 .
\end{equation}
Then $\Delta<0$ and $A,B$ are odd, including when $p=2$. Thus $K=\Q(\sqrt\Delta)$ has odd discriminant. Its maximal order contains
\[
       \pi=\frac{A+\sqrt\Delta}{2},\qquad
       \alpha=\frac{B+\sqrt\Delta}{2}=\pi-D .
\]
Their norms are
\[
            \pi\bar\pi=p^n,\qquad
            \alpha\bar\alpha=Du=(p^{k_0/m}Y)^m .
\]

The trace $A$ is prime to $p$. A prime ideal dividing both $\pi$ and $\bar\pi$ would divide both the trace and norm, an impossibility. Thus $p$ splits and $(\pi)=\pa^n$ for one of its primes. Similarly $B$ is prime to $pY$, so $(\alpha)$ is relatively prime to $(\bar\alpha)$. In a quadratic field this forces every rational prime dividing the norm to split, with just one prime in the pair occurring in the ideal. Hence
\[
                              (\alpha)=I^m
\]
for an integral ideal $I$ of the maximal order. These assertions use the maximal order even if $\Delta$ is not fundamental.

Choose a prime $h\equiv11\pmod {12}$ away from $2p$ and all possible values of $b-1$, using Dirichlet's theorem. Impose $h\mid Y$. Then $\Delta$ is the nonzero square $(b-1)^2 D^2$ modulo $h$. Since $h$ splits in $K$ and is inert in both $\Q(i)$ and $\Q(\sqrt{-3})$, the only units of $\OO_K$ are signs. This avoids a unit correction in the residue tests.

\subsection{Two residue characters}
We recall the short character-sum argument needed to impose independent conditions. We use the multiplicative character bound of Weil \cite{Weil}, in the form of \cite[Theorem 5.41]{LN}.

\begin{lemma}\label{lem:characters}
Fix $M\ge2$. Let $v$ be a prime with $M\mid v-1$ and let $\chi$ be a character of exact order $M$ on $\F_v^\times$. Let $l_1,l_2,l_3$ be linear polynomials with nonzero leading coefficients and pairwise distinct roots modulo $v$. For any three $M$th roots of unity $\xi_j$, the number of $w\in\F_v$ off these roots with $\chi(l_j(w))=\xi_j$ for all $j$ is
\[
                         \frac{v}{M^3}+O_M(\sqrt v).
\]
The estimate is uniform in the three polynomials.
\end{lemma}

\begin{proof}
Away from the roots the indicator of the $j$th condition is
\[
                 \frac1M\sum_{a=0}^{M-1}
                         \xi_j^{-a}\chi(l_j(w))^a .
\]
In the product the constant term contributes $(v-3)/M^3$. Every other term has character argument $\prod l_j^{a_j}$ with some multiplicity strictly between $0$ and $M$. The distinctness of the roots ensures that this is not an $M$th power even up to a scalar over an algebraic closure. The Weil bound applies, and omitting the at most three exceptional arguments changes a sum by at most three.
\end{proof}

Take $M=\lcm(1,2,\ldots,m)$. Choose two sufficiently large distinct primes $v_1,v_2\equiv1\bmod 2M$ avoiding $2hp$, all possible $b-1$, and the prime divisors of $m$. At each prime fix a character of order $M$. We arrange the following table at chosen primes of $K$ above them, writing $\xi$ for a primitive $M$th root of unity.
\begin{equation}\label{eq:table}
\begin{array}{c|cc}
 &\chi(\alpha)&\chi(\pi)\\ \hline
 v_1&\xi&1\\
 v_2&1&\xi
\end{array}
\end{equation}
All entries in the table refer to nonzero residues. Since $2M\mid v_i-1$, the characters kill both signs.

To arrange a row, work first in $\F_v$ and seek $w$ representing $\alpha$. By its trace and norm equations,
\[
      w^2-((b-1)D-u)w+Du=0
      \quad\Longleftrightarrow\quad
      u=\frac{w((b-1)D-w)}{w+D}
\]
away from $w=-D$. The image of $\pi$ will then be $w+D$. The three factors
\[
                       w,\quad (b-1)D-w,\quad w+D
\]
have distinct roots by construction. Prescribe the first and third character values by \eqref{eq:table}, and the second so that $\chi(u)=1$. Lemma~\ref{lem:characters} supplies such a $w$. We may also exclude $\Delta=0\bmod v$, since the expression for $u$ is nonconstant of degree at most two and $\Delta$ is quadratic in $u$ with leading coefficient one. This excludes at most four further values. The choice of the lower bound on $v$ depends only on the fixed data.

The kernel of $\chi$ is the group of $M$th powers. Since $m\mid M$, we can choose $Y$ with $Y^m=u$ modulo $v$. The root $w$ makes the discriminant a nonzero square, so $v$ splits in $K$. The two reductions of $\alpha$ at the primes over $v$ are the two distinct roots of its polynomial, giving the desired choice of prime. This argument is independent of any index between $\Z[\alpha]$ and $\OO_K$, as $v$ does not divide $\Delta$.

\subsection{Counting the fields}
All congruences so far specify at least one residue class for $Y$ of modulus bounded in terms of $p,m$, by the Chinese remainder theorem. The residue itself may depend on $n$. The interval in \eqref{eq:interval} has length
\[
 \big((\sqrt b+1)^{2/m}-(\sqrt b-1)^{2/m}\big)
                           p^{(n-c)/(2m)}
           \gg_{p,m} p^{n/(2m)}.
\]
For a fixed $K$ and fixed $n$ there are at most four possible $\pi$ with the stated ideal and norm. There are two choices of prime and at most two generators of its $n$th power. The trace fixes $Y$ since $Y>0$. Thus even allowing nonsquarefree $\Delta$ we obtain $\gg_{p,m}p^{n/(2m)}$ distinct fields. The discriminant of $K$ divides $\Delta$ and has absolute value at most $4p^n$.

Suppose $[\pa]$ has order less than $n$. Some prime $l\mid n$ then has $\pa^{n/l}$ principal. For $l\le m$ this contradicts the second row of \eqref{eq:table}. Indeed $\pi$ would be an $l$th power up to a sign, whereas $\chi^{M/l}(\pi)$ has order $l$. For $l>m$ a generator of $\pa^{n/l}$ is nonrational because its ideal is not fixed by conjugation. It has norm $p^{n/l}$ and integral trace of absolute value at most $2p^{n/(2l)}$. These determine the quadratic field. Consequently the total number of fields lost is at most
\[
               O\big(n p^{n/(2(m+1))}\big)=o(p^{n/(2m)}).
\]

In the remaining fields consider the map in Theorem~\ref{th:orders}. A nontrivial kernel contains an element of prime order $l$. The exact order of $[\pa]$ forces $l\mid m$. Such a relation would make
\[
                        \pa^{a n/l} I^{b' m/l}
\]
principal, with exponents parametrized by $a,b'$ modulo $l$, and the first factor omitted if $l\nmid n$. Raising a generator to the $l$th power yields $\pi^a\alpha^{b'}$ up to a sign. Now apply $\chi^{M/l}$ in the two rows of \eqref{eq:table}. They force $b'=a=0\bmod l$, proving injectivity and completing the proof of Theorem~\ref{th:orders}.

\begin{corollary}\label{cor:choices}
For any prime power $m=\ell^a$, infinitely many distinct fields as above may be taken with $n\equiv1\bmod 2m$. The localized class of $I$ has exact order $m$ in $\Pic(\OO_K[1/p])$. If $\ell$ is odd one can also require $\ell$ unramified in $K$.
\end{corollary}

\begin{proof}
Localization kills precisely the subgroup generated by the primes above $p$, which have inverse classes. The direct-sum assertion proves the exact order. For the additional condition, $c=1$ and $b=p$. When $\ell=p$ the prime already splits. If $\ell\ne p$ and $p\not\equiv1\bmod\ell$, impose $\ell\mid Y$. Then $\Delta\equiv(p-1)^2D^2\ne0\bmod\ell$. If $p\equiv1\bmod\ell$, we have $\Delta\equiv u(u-4)\bmod\ell$. Take $Y=1\bmod\ell$ for $\ell\ge5$ and $Y=-1\bmod3$ for $\ell=3$, using that $m$ is odd. These choices are compatible with \eqref{eq:interval}, and $h$ can be chosen different from $\ell$. These extra conditions change the bounded modulus in the count by at most a constant factor. The lower bound grows along the indicated progression, so a fresh field may be chosen after any finite list has been used.
\end{proof}

\section{Elliptic curves and fields of definition}\label{sec:curves}

Fix one field from Corollary~\ref{cor:choices}. Write $\OO=\OO_K$, let $m=\ell^a$ be the order of $[I]$, and keep the notation $\pi,\pa,n$ of the preceding section. Thus $n$ is odd and prime to $\ell$. We will prescribe two split auxiliary primes $q,r$. They must represent a particular ideal class and the relevant subgroups of torsion points must be constant over a common finite extension of degree prime to $\ell$.

\subsection{The ordinary curve}
The integer $A$ of \eqref{eq:norms} satisfies
\[
                   |A|<2p^{n/2},\qquad p\nmid A.
\]
By Waterhouse \cite[Theorems 4.1 and 4.2]{Waterhouse} there is an ordinary elliptic curve $E$ over $k_0'=\F_{p^n}$ with this trace and endomorphism ring $\OO$. We fix the identification sending the $p^n$-power Frobenius endomorphism to $\pi$. Equivalently the ordinary isogeny class has characteristic polynomial $Z^2-AZ+p^n$ and we choose its maximal order. The geometric endomorphism ring of an ordinary elliptic curve is an order in an imaginary quadratic field. Since the entire maximal order already acts over $k_0'$, the endomorphism ring does not increase over the algebraic closure.

These facts include the case $p=2$. Ordinary reduction is controlled by $p\nmid A$, independently of the parity of the auxiliary torsion order. In particular, when constructing $p$-torsion in the ring of varieties we still use geometric translations of order prime to $p$.

\begin{lemma}\label{lem:split}
For each rational prime $q\ne p$ splitting as $\qa\bar\qa$ in $\OO$, the two subgroups
\[
             E[\qa],\quad E[\bar\qa]\qquad\text{of }E[q]
\]
are one-dimensional $\F_q$-spaces over an algebraic closure. Frobenius acts on them by reduction of $\pi$ at $\qa,\bar\qa$, respectively.
\end{lemma}

\begin{proof}
Reduction gives an injection
\[
                  \OO/q\OO\longrightarrow\End_{\F_q}(E[q]).
\]
In fact an endomorphism killing $E[q]$ factors through multiplication by $q$ by the quotient property of that isogeny. The two nonzero idempotents of $\F_q\times\F_q$ projecting onto the factors therefore have nonzero images, complementary in a two-dimensional space. This gives the asserted lines, and the scalar statement follows from the action of $\OO$.
\end{proof}

\subsection{Auxiliary primes and the transfer degree}
Let $H_K$ denote the Hilbert class field of $K$. We use the Artin isomorphism with the ideal class group, with Frobenius acting by the residue cardinality power. The existence and reciprocity theorems of class field theory and the Chebotarev density theorem are used in their standard number-field forms \cite{Neukirch}.

\begin{proposition}\label{prop:aux}
There are distinct odd primes $q,r$ different from $p$ and primes $\qa\mid q,\ra\mid r$ of residue degree one in $K$, away from ramification, such that
\[
               [\qa]^{-1}=[\ra]^{-1}=[I]
\]
in multiplicative ideal class notation. All four lines for the primes and their conjugates are constant over one $F=\F_{p^N}$ containing $k_0'$ with $\ell\nmid N$. We can arrange the following additional conditions.
\begin{enumerate}
\item If $\ell$ is odd, $q,r\equiv-1\bmod\ell$.
\item If $\ell=2$, $q,r\equiv3\bmod4$ and the two eigenvalues of Frobenius at each prime are squares in its prime field.
\end{enumerate}
\end{proposition}

\begin{proof}
First suppose that $\ell$ is odd. Corollary~\ref{cor:choices} guarantees that $H_K/\Q$ is unramified at $\ell$, since $K/\Q$ and $H_K/K$ are. Every nontrivial subfield of $\Q(\zeta_\ell)$ is ramified at $\ell$ by total ramification. Thus $H_K$ and $\Q(\zeta_\ell)$ intersect trivially over $\Q$. In the compositum we may prescribe the Artin element of $[I]^{-1}$ over $K$ and inversion on the roots of unity simultaneously. Chebotarev over $K$ gives a positive-density set of prime ideals with these conditions. Those of residue degree greater than one over $\Q$ have density zero, since their number of norm at most $X$ is $O(\sqrt X)$ for a quadratic field. Excluding finitely many primes we can choose two with distinct underlying odd rational primes as required.

Take
\[
                     N=n\lcm(q-1,r-1).
\]
This integer is prime to $\ell$ since $q-1,r-1\equiv-2\bmod\ell$. The orders of all four residue scalars divide $N/n$, so Lemma~\ref{lem:split} proves the claim.

Now let $\ell=2$. The previous choice of extension degree would be even at any odd auxiliary prime. Instead consider
\[
                   W=K(i,\sqrt{\pi},\sqrt{\bar\pi}).
\]
The three defining square classes are independent. In fact any product containing $\pi$ or $\bar\pi$ once has odd valuation at $\pa$ or $\bar\pa$, since $n$ is odd. Adjoining its square root ramifies there, also at a dyadic prime, as the valuation group acquires a half-integer. The remaining possible nontrivial product is $-1$. The dyadic completions of $K$ are unramified over $\Q_2$ by oddness of its discriminant, whereas $\Q_2(i)/\Q_2$ is ramified. Thus $K(i)/K$ is ramified at two. This proves independence and shows that every quadratic subextension of $W/K$ is ramified at a finite place.

Consequently $W\cap H_K=K$. Indeed any nontrivial subextension of a multiquadratic extension contains a quadratic one. Prescribe inversion on $i$, the identity on both square roots and the Artin element of $[I]^{-1}$ on $H_K$. These choices are compatible. As before take two degree-one primes in the resulting Chebotarev set, excluding all primes at which any residue used in the argument could be zero. Inversion gives the congruences modulo four. The two square roots reduce to square roots in the residue field, and reduction of $\bar\pi$ at $\qa$ corresponds to reduction of $\pi$ at $\bar\qa$, and likewise at $\ra$. In a field of size $q\equiv3\bmod4$ the group of nonzero squares has odd order. Take $N$ to be $n$ times the least common multiple of the four scalar orders. It is odd, as required.
\end{proof}

\subsection{Tensoring with an ideal}
We recall the construction with projective modules to fix the directions of the quotient isogenies. It is a special case of Serre's tensor construction, discussed for instance in \cite{AmirKhosravi}. If $P$ is a finite projective $\OO$-module, write
\[
                          E_P=P\otimes_\OO E .
\]
Choose an idempotent cutting $P$ out of $\OO^s$ and take the corresponding summand of $E^s$. The images of an idempotent and its complement are complementary abelian subvarieties, with inverse decomposition given by the two projectors. Matrix multiplication shows independence of the presentation and functoriality in $P$. This construction is defined over $k_0'$.

For clarity, over every field of definition in use one has
\begin{equation}\label{eq:Hom}
       E_{P\oplus Q}=E_P\times E_Q,\qquad
       \Hom(E,E_P)=P
\end{equation}
up to the natural identifications. For free modules this is the matrix description of morphisms of powers of $E$. Applying the chosen projectors proves the general case. A fractional ideal $J$ gives an elliptic curve $E_J$, since $J$ is isomorphic to $\OO$ after tensoring with $\Q$, and the induced morphisms from clearing denominators are inverses up to scalar isogenies.

If $\qa$ is as above, the inclusion $\OO\subset\qa^{-1}$ gives a quotient
\begin{equation}\label{eq:isog}
               E\longrightarrow E_{\qa^{-1}},\qquad
               \ker=E[\qa].
\end{equation}
Indeed $\qa^{-1}\otimes E$ is the sheaf $\Hom_\OO(\qa,E)$ by projectivity, as follows first for a free module and then for a summand. On sections the map sends $x$ to $(a\mapsto ax)$. The same reasoning for a projective module $P$ gives the quotient by $P\otimes E[\qa]$ on $E_P$.

\subsection{Surfaces in a cyclic string}
Put
\[
            P_j=\OO\oplus I^j,\qquad
            A_j=E_{P_j}=E\times E_{I^j}\qquad(j\in\Z).
\]
We base change to $F$ of Proposition~\ref{prop:aux}. The isomorphism class of $A_j$ is periodic modulo $m$. We use the standard classification of finite projective modules over a Dedekind domain by rank and determinant \cite{Bourbaki}. In particular $J_1\oplus J_2\simeq\OO\oplus J_1J_2$ for invertible ideals. One direct proof chooses relatively prime integral representatives for the two classes by approximation. The sum map to $\OO$ then splits and its kernel identifies with the product ideal.

For a choice of prime $\mathfrak a$ in $\{\qa,\bar\qa\}$ let $\epsilon=1$ for $\qa$ and $-1$ for $\bar\qa$. By the choice of ideal classes the class of $\mathfrak a^{-1}$ equals $[I]^\epsilon$. Set $D_{\mathfrak a,j}=A_j[\mathfrak a]$, a constant plane over $\F_q$ acting by translations over $F$.

\begin{lemma}\label{lem:quot}
For any line $U\subset D_{\mathfrak a,j}$ and for the whole plane one has
\[
 A_j/U\simeq A_{j+\epsilon},\qquad
 A_j/D_{\mathfrak a,j}\simeq A_{j+2\epsilon}
\]
over $F$. These isomorphisms are $\OO$-linear. The same statements hold at $r$, and the two shifts add for any pair of such subgroups at the distinct primes.
\end{lemma}

\begin{proof}
The two off-diagonal modules of endomorphisms of $P_j$ are $I^j$ and $I^{-j}$. Reduction modulo $\mathfrak a$ maps each onto the corresponding space of linear maps between the two residue summands. This follows by localizing the invertible ideal at $\mathfrak a$ or by reducing its projective presentation. Hence elementary shears on $P_j$ induce all elementary shears on its residue plane, and these act transitively on lines. Tensoring with $E[\mathfrak a]$ identifies this action with that on $D_{\mathfrak a,j}$. All the automorphisms are defined over $F$.

It therefore suffices to quotient one coordinate for a line and both for the full plane. Formula~\eqref{eq:isog} multiplies the corresponding summand ideals by $\mathfrak a^{-1}$. The rank stays two and the determinant class shifts by $\epsilon$ or $2\epsilon$. This proves the displayed isomorphisms. Quotient by a subgroup of $q$-power order is an isomorphism on $r$-torsion and preserves the $\OO$-action, so it identifies the chosen $r$-plane and takes a line to a line. This proves the last assertion.
\end{proof}

\section{A two-prime relation in the ordinary ring}\label{sec:burnside}

We prove the translation relation needed for the surfaces of Section~\ref{sec:curves}. The proof follows the two-prime construction of Ganz \cite[Sections 3--4]{Ganz2}. We include the lattice isomorphism, the passage to varieties and the coefficients of the resulting polynomial. This will make explicit why the relation works over a finite field and why it has a useful lowest term as well as a useful highest term.

\subsection{A pair of permutation sets}
For a prime $u$ let $D_u$ be the additive group $\F_u^2$. Denote its set of lines by $\mathcal H_u$ and put
\[
 X_u=D_u\sqcup u\{*\},\qquad
 Y_u=\coprod_{H\in\mathcal H_u} D_u/H ,
\]
where the first summand of $X_u$ is regular and the $u$ points are fixed. Both sets have $u(u+1)$ elements. For a finite group $G$ let $B(G)$ be its Burnside ring, with disjoint union and Cartesian product as operations. We write a $G$-set also for its class when there is no risk of confusion.

For $J\le G$ the mark $m_J(W)=|W^J|$ defines a ring homomorphism $B(G)\to\Z$. The marks are jointly injective. Indeed the transitive sets $G/H$ for conjugacy classes of subgroups form a basis, and the mark table is triangular when subgroups are ordered by size, with nonzero diagonal given by normalizer indices.

The marks of $X_u-Y_u$ vanish at every proper subgroup of $D_u$. At a line the fixed points on $X_u$ are precisely its $u$ singleton orbits, and on $Y_u$ they are the $u$ cosets for that line. At the trivial subgroup the assertion is equality of lengths. The full mark equals $u$.

\begin{lemma}\label{lem:lattice}
There is an integral $D_u$-equivariant homomorphism
\[
                     f_u:\Z[X_u]\longrightarrow\Z[Y_u]
\]
which becomes invertible over $\Z[1/u]$.
\end{lemma}

\begin{proof}
Send a regular basis element to the sum of its quotient images and the fixed basis elements bijectively to the constant vectors of all but one of the quotient summands. In the group ring with $u$ inverted let $e_H$ denote averaging over $H$. The idempotents $e_H-e_{D_u}$ as $H$ ranges over the lines are pairwise orthogonal and sum to $1-e_{D_u}$. Orthogonality follows from $e_He_{H'}=e_{D_u}$ for distinct lines. The sum follows by counting each nonzero vector in its unique line.

On the regular module the summand for $e_H-e_{D_u}$ is the augmentation kernel in the $H$-invariants. The quotient map to $D_u/H$ identifies it with the corresponding augmentation kernel, by inverse averaging over each coset. The other quotient maps kill it. It remains to check constants. The regular constant vector maps to $u$ times the sum of the $u+1$ quotient constant vectors. Together with the images of the fixed points this is a basis after inverting $u$.
\end{proof}

\subsection{Combining two denominators}
For distinct primes $q,r$ put $G=D_q\times D_r$ and consider
\begin{align*}
 \mathcal S&=(X_q\times X_r)\sqcup(Y_q\times Y_r),\\
 \mathcal T&=(X_q\times Y_r)\sqcup(Y_q\times X_r).
\end{align*}
These are $G$-sets with
\begin{equation}\label{eq:mark}
        \mathcal S-\mathcal T=(X_q-Y_q)(X_r-Y_r).
\end{equation}
The factors on the right are inflated from the two projections. Each subgroup is the product of its primary parts, so only the full mark of \eqref{eq:mark} is nonzero, and this mark is $qr$.

\begin{lemma}\label{lem:two}
The integral permutation lattices of $\mathcal S$ and $\mathcal T$ are isomorphic over $\Z[G]$.
\end{lemma}

\begin{proof}
Write $f=f_q$, $g=f_r$. Choose powers $q^a,r^b$ so that $f'=q^af^{-1}$ and $g'=r^bg^{-1}$ are integral by Lemma~\ref{lem:lattice}. Choose $u,v\in\Z$ with $uq^a+vr^b=1$. The matrices
\[
       \begin{pmatrix}g&u f'\\ f&-v g'\end{pmatrix},
       \qquad
       \begin{pmatrix}v g'&u f'\\ f&-g\end{pmatrix}
\]
give maps in the two directions in the displayed order of summands. Identity tensor factors are suppressed. Off-diagonal terms in both products vanish because maps on different tensor factors commute. Both diagonal terms are the identity by the equation for $u,v$.
\end{proof}

\subsection{A support polynomial for a torsor}
Suppose $X\to Y$ is a torsor for the finite constant group $G$, and all quotients $X/J$ under consideration are varieties. For a $G$-set $W$ form the torus over $Y$ obtained by twisting $\mathbb G_m^W$ by the torsor with its permutation of coordinates. We need its total-space class in the absolute ring. Denote by $\mathcal E_X$ the additive evaluation
\[
   B(G)[z]\longrightarrow R_F,\qquad
   [G/J] z^a\longmapsto [X/J]\Lef^a ,
\]
where $F$ is the ground field. No compatibility with multiplication of two Burnside classes is asserted.

\begin{lemma}\label{lem:support}
There is a polynomial $P_W(z)\in B(G)[z]$ whose evaluation under $\mathcal E_X$ equals the class of the twisted torus and whose marks satisfy
\[
            m_J(P_W(z))=\prod_{O\in J\backslash W}(z^{|O|}-1)
\]
for every subgroup $J\le G$.
\end{lemma}

\begin{proof}
Start with $P_\varnothing=1$. The twist of $\A^W$ is a vector bundle by descent, hence has class $\Lef^{|W|}[Y]$. Stratify by the subset of coordinates that are nonzero. The union for one $G$-orbit of supports is invariant and locally closed. For a support $U$ with setwise stabilizer $H$ the corresponding stratum after descent is the torus associated with $U$ and the $H$-torsor $X\to X/H$. This follows from the description of the union as the induction of the $H$-stratum with support $U$.

Consequently one may define the polynomial by
\[
 P_W(z)=z^{|W|}[G/G]-
     \sum_{[U]\ :\ U\subsetneq W}\operatorname{Ind}_{G_U}^{G}
                               P_U(z),
\]
where the sum runs over support orbits and induction is coefficientwise. The identification of evaluations follows on a transitive set $G_U/J$ from $\operatorname{Ind}_{G_U}^G(G_U/J)=G/J$. This gives the absolute class by induction on $|W|$.

For the marks, a fixed coset of $G_U$ under $J$ corresponds to one $J$-invariant translate of the support $U$. The fixed-coset formula for the mark of an induced set therefore sums over all invariant supports. Such supports are exactly the unions of $J$-orbits on $W$. The recursion at $J$ is the expansion
\[
 z^{|W|}=\prod_{O\in J\backslash W}\big(1+(z^{|O|}-1)\big)
\]
with the full-support term solved for using the smaller terms. This proves the formula.
\end{proof}

The descent here uses ordinary vector bundles and tori. In particular no decomposition of a cover into Zariski trivial torsors is required. The analogous orbit description of quasi-split tori over a field appears in R\"okaeus \cite{Rokaeus}.

\subsection{The polynomial and its extreme coefficients}
If $J$ is proper in $G$ the restricted $J$-sets $\mathcal S,\mathcal T$ are isomorphic by their marks on all subgroups of $J$. Thus the product formula in Lemma~\ref{lem:support} shows that $P_{\mathcal T}-P_{\mathcal S}$ has all proper marks zero. Since the transitive basis and the mark basis are related by an invertible rational matrix, the space of rational Burnside elements with all proper marks zero is one-dimensional. It follows that
\begin{equation}\label{eq:poly}
         P_{\mathcal T}(z)-P_{\mathcal S}(z)
                        =P_{q,r}(z)(\mathcal S-\mathcal T)
\end{equation}
for a rational polynomial $P_{q,r}$. Its coefficients are integers. Indeed the coefficient of the regular orbit $[G/1]$ in $\mathcal S-\mathcal T$ is one, so the same transitive coordinate of the left side recovers $P_{q,r}$.

Let $a=2q(q+1)r(r+1)$. Both sets have size $a$. The full mark on the left side has coefficient $qr$ at $z^{a-1}$, because $\mathcal T$ has no fixed points and $\mathcal S$ has $qr$. The top terms cancel. The full mark on the right side divides this coefficient by $qr$. Thus $P_{q,r}$ is monic of degree $a-1$.

Hereafter $q,r$ are odd. Each orbit length is then odd and $a$ is even, so each set has an even number of full-group orbits. The constant terms of the full mark products coincide. Inverting $z$ in each orbit factor gives
\[
 z^{|O|}(z^{-|O|}-1)=-(z^{|O|}-1).
\]
The signs cancel in each product, giving
\begin{equation}\label{eq:reciprocal}
 P_{q,r}(0)=0,\qquad z^aP_{q,r}(1/z)=P_{q,r}(z),\qquad
                    [z]P_{q,r}=1 .
\end{equation}
In particular $P_{q,r}(z)/z$ is an integral polynomial reciprocal in width $a-2$ with constant and leading coefficients one.

\subsection{The relation}
By Lemma~\ref{lem:two} the two split tori with permuted coordinates are equivariantly isomorphic. Indeed the character lattices give the contravariant description of split tori by integral matrices, and inverses of integral lattice isomorphisms are integral. The induced monomial isomorphism descends under the torsor. Evaluating \eqref{eq:poly} thus gives
\begin{equation}\label{eq:ann}
                 P_{q,r}(\Lef)\,\mathcal E_X(\mathcal S-\mathcal T)=0
                          \quad\text{in }R_F .
\end{equation}

Take $X=A_j$ and let $G$ act by translations with the planes chosen at $q,r$. Their intersection is trivial by coprimality, and the quotient map is a finite étale torsor. The terms at one plane in \eqref{eq:mark} correspond to
\[
      [A_j]-\sum_{|U|=q}[A_j/U]+q[A_j/D_{\mathfrak a,j}].
\]
All $q+1$ lines give the same class by Lemma~\ref{lem:quot}. Define
\[
     B_m=\Z[s,s^{-1}]/(s^m-1),\qquad
     \Phi:B_m\longrightarrow R_F,\qquad s^j\longmapsto[A_j]
\]
additively. For $\epsilon\in\{1,-1\}$ put
\[
          B_q^\epsilon=(1-s^\epsilon)(1-qs^\epsilon)
                  =1-(q+1)s^\epsilon+qs^{2\epsilon}.
\]
We use the corresponding notation for $r$.

\begin{proposition}\label{prop:relation}
For every $v\in B_m$ and both independent choices of signs,
\[
           P_{q,r}(\Lef)\Phi(vB_q^\epsilon B_r^\delta)=0
                        \quad\text{in }R_F .
\]
\end{proposition}

\begin{proof}
Take $v=s^j$. Each pair of transitive summands of the two factors in \eqref{eq:mark} contributes the quotient by the product of the corresponding subgroups. Lemma~\ref{lem:quot} adds the two shifts, giving precisely the displayed expression by \eqref{eq:ann}. Additivity now suffices. In particular the product inside $\Phi$ has been justified by a single action on one surface.
\end{proof}

\section{Integral determinant tests}\label{sec:tests}

The relation of Proposition~\ref{prop:relation} takes place over a finite field. We will test its consequences over an arbitrary algebraically closed extension $\Omega$ of $\F_p$. This will prove their persistence over every intermediate field. In this section write
\[
                    \Lambda=\Zp,\qquad \OO'=\OO[1/p].
\]
We give the construction for more than one source motive, as the choice of source is what will distinguish the uncountable families.

\subsection{From scissor relations to split sums}
Use geometric motives over $\Omega$ with coefficients $\Lambda$, with the covariant convention for smooth projective varieties. Denote by $\DM_{\rm gm}$ the triangulated category and by $\Chow$ its additive pseudo-abelian category of Chow motives. Put $L=\Lambda(1)[2]$. We use juxtaposition for tensor product, and superscript $\vee$ for categorical duality. Thus
\[
                h(\PP^1)=\one\oplus L,\qquad h(X)^\vee=h(X)L^{-d}
\]
for $X$ smooth projective of pure dimension $d$ in the second formula.

Here are the precise motivic inputs. We use homotopy invariance, the tensor formula for smooth varieties and the Gysin triangle in the construction of geometric motives \cite{Voevodsky}. Over our perfect field with $p$ inverted, we use the following consequences of Bondarko \cite[Proposition 3.1.3 and Remark 3.5.2(2)]{Bondarko}.
\begin{enumerate}
\item Inclusion induces isomorphisms
\[
\begin{split}
  K_0^{\rm split}(\Chow^{\rm eff}) &\simeq K_0(\DM_{\rm gm}^{\rm eff}),\\
  K_0^{\rm split}(\Chow) &\simeq K_0(\DM_{\rm gm}).
\end{split}
\]
On the left one imposes direct sum relations. On the right one uses triangles.
\item For smooth $U$ of pure dimension $d$ both $M(U)$ and $M(U)^\vee L^d$ are effective. The second object is the motive with compact support.
\end{enumerate}
The first input permits the use of an invariant additive on direct sums in a setting where the original scissor relation comes from a triangle. We will use the effectivity of the two objects separately.

\begin{proposition}\label{prop:measure}
There is a ring homomorphism
\[
                  \chi:R_\Omega\longrightarrow K_0^{\rm split}(\Chow)
\]
sending a smooth equidimensional $U$ to the class corresponding to $[M(U)^\vee L^{\dim U}]$. It sends $[X]$ to $[h(X)]$ for smooth projective $X$, and $\Lef$ to $[L]$.
\end{proposition}

\begin{proof}
Let $Z$ be a smooth closed subvariety of pure codimension $c$ in a smooth $d$-fold $U$. The Gysin triangle has terms
\[
                  M(U-Z),\quad M(U),\quad M(Z)L^c .
\]
Dualize and tensor with $L^d$. The term from $Z$ becomes $M(Z)^\vee L^{d-c}$. This proves the required identity for removing $Z$. Disjoint smooth components can be handled separately.

For the extension to singular varieties, any closed subset of a smooth variety admits a finite decomposition into smooth pieces removed successively as closed subsets of the remaining open variety. Indeed, first treat the smaller closed part complementary to a dense smooth open of the subset, by induction on dimension. The remaining smooth part is then closed in the remaining ambient space. This procedure works over the perfect field $\Omega$ and can be refined by dimension. It gives the same sum for cutting a smooth piece by any finite collection of closed subsets, by applying the procedure repeatedly. For a finite locally closed partition, cut by the closures and the closed boundaries of the partition pieces. This refines the partition. Refining two smooth stratifications in this way, with the strata of their intersections further stratified in common, proves independence. It also gives additivity for arbitrary closed subsets. Equivalently, this last induction can be made on the dimension of the boundary of a common dense smooth open of two stratifications.

Products of smooth strata are smooth and the tensor formula and duality give multiplicativity on them. The remaining assertions follow from projective duality and homotopy invariance.
\end{proof}

\subsection{Integral numerical correspondences}
For Chow motives $T,C$ write
\[
 \mathcal N(T,C)=\{f:T\to C \mid \tr(gf)=0
                                      \text{ for all }g:C\to T\}.
\]
In this definition $\tr$ is the categorical trace with values in $\Lambda$. Set
\[
 \Hom_{\num}(T,C)=\Hom_{\Chow}(T,C)/\mathcal N(T,C).
\]
The cyclic trace identity makes composition well defined on these quotients. The quotient here is taken inside the integral theory with $p$ inverted. In particular, it is essential to keep track of the image of the original correspondences inside the rational quotient.

For each prime $\la\ne p$ we use graded rational $\la$-adic homology as a realization of Chow motives, with homological degree two assigned to $L$. We use the symmetry with the usual graded signs. Cycle action, composition and the trace formula are the standard formalism of Weil cohomology \cite{Kleiman,Fulton}. In particular the trace becomes the alternating trace on the graded vector space. If a map acts as zero on this realization then it is numerically zero. We never require the converse.

\begin{lemma}\label{lem:finite}
The module $\Hom_{\num}(T,C)$ is finite torsion-free over $\Lambda$. If $\OO'$ acts on $T$ through a unital homomorphism $\OO'\to\End(T)$, then precomposition makes this quotient a finite projective $\OO'$-module.
\end{lemma}

\begin{proof}
Use the pairing $(f,g)\mapsto\tr(gf)$. For any finite collections $f_i,g_j$ the matrix of pairings has rational rank bounded by the dimension of the space of linear maps between the two finite-dimensional graded realizations at a fixed $\la\ne p$. Indeed its rank is unchanged on passing from $\Q$ to $\Q_\la$, and there the pairing factors through the space of linear maps.

Select a nonsingular minor of maximum size $e$, with reverse maps $g_1,\ldots,g_e$. If $e=0$ the quotient is zero. Otherwise the map
\[
              f\longmapsto (\tr(g_1 f),\ldots,\tr(g_e f))
\]
has kernel exactly $\mathcal N(T,C)$. To see this, append a column for an $f$ in the kernel and a row for any reverse map $g$. The resulting determinant is the chosen minor times $\tr(gf)$ and must vanish. Thus the quotient embeds in $\Lambda^e$, proving the first assertion by noetherianity.

Precomposition defines a right module, which we regard as a left module by commutativity. Each nonzero element of $\OO'$ times its conjugate is a nonzero element of $\Lambda$. Torsion-freeness over $\Lambda$ therefore implies torsion-freeness over $\OO'$. The latter ring is Dedekind and the same finite set of generators suffices, proving projectivity.
\end{proof}

For a finite projective $\OO'$-module $V$ of rank $a$ define
\[
                     \delta(V)=[\textstyle\bigwedge^a_{\OO'} V]
                              \in\Pic(\OO').
\]
Here $\delta(0)=0$ and we use additive notation on the Picard group. Exterior multiplication gives $\delta(V\oplus W)=\delta(V)+\delta(W)$. Nothing in the definition divides the resulting group by its $p$-primary torsion.

\subsection{Degree bounds and the two filtrations}
Suppose $T$ has an action as in Lemma~\ref{lem:finite} and realization concentrated in degree $\nu$, with $\nu=1$ or $2$. In degree two impose additionally
\begin{equation}\label{eq:zero}
             \Hom_{\num}(TL^{-1},C)=0
                   \quad\text{for every effective Chow motive }C.
\end{equation}
Define on Chow motives
\begin{equation}\label{eq:test}
       \Dets_T(C)=\sum_{j\in\Z}
                  \delta\big(\Hom_{\num}(TL^j,C)\big)t^j .
\end{equation}
The summands require degree $\nu+2j$ of $C$, by the trace argument. Thus the support is finite. The trace pairing on a direct sum can be tested by the reverse maps on each summand separately. Consequently \eqref{eq:test} descends to the split Grothendieck group. Tensoring both arguments by $L$ is an equivalence preserving the pairings since $L$ has categorical dimension one. We obtain $\Dets_T(CL)=t\Dets_T(C)$.

\begin{proposition}\label{prop:degrees}
Composition with $\chi$ gives an additive test, still denoted by $\Dets_T$, with
\[
 \Dets_T:R_\Omega\longrightarrow \Pic(\OO')[t],\quad
 \deg\Dets_T([X])\le\dim X-1,\quad
 \Dets_T(\Lef x)=t\Dets_T(x).
\]
It extends continuously to $C_\Omega$ with values in $\Pic(\OO')((\ttt))$ and commutes there with scalar multiplication by $\Z((\ttt))$.
\end{proposition}

\begin{proof}
Take a smooth $U$ of dimension $d$. The compactly supported class comes from a finite signed sum of effective Chow motives. These have no negative homological degrees, being summands of sums of motives of smooth projective varieties. This rules out $j<0$ for $\nu=1$, and all $j<-1$ for $\nu=2$. In the latter case \eqref{eq:zero} rules out the remaining negative index.

For the other bound, write the class of $M(U)$ itself as a finite signed sum of effective Chow motives. Dualizing these terms and tensoring by $L^d$ gives a presentation of the same compactly supported class using terms of homological degrees at most $2d$. Thus $\nu+2j\le 2d$ for every nonzero coefficient. The two presentations need not have the same terms. They have the same image under \eqref{eq:test} since duality on geometric motives induces duality on the split Chow group by the inclusion isomorphism. Stratification and Lemma~\ref{lem:filtration} finish the proof.
\end{proof}

This proof of the degree bounds uses no lifting of an additive invariant from a complex by taking cohomology of that complex. In particular it does not require numerical equivalence to agree with homological equivalence.

\subsection{Calculation for the ordinary surfaces}
For an elliptic curve $D$ the origin and structure map supply integral projectors giving
\[
                         h(D)=\one\oplus h_1(D)\oplus L .
\]
We write $H=h_1(E)$ and $\Dets_E=\Dets_H$. The action is induced by $\End(E)=\OO$. All endomorphisms and Hom groups here are geometric. The rigidity of homomorphisms of abelian varieties ensures that extension between algebraically closed fields leaves these groups unchanged \cite{Mumford}.

\begin{lemma}\label{lem:ell}
For elliptic curves $D,D'$ one has
\[
 \Hom_{\Chow}(h_1(D),h_1(D'))=
 \Hom_{\num}(h_1(D),h_1(D'))=\Hom(D,D')\otimes\Lambda ,
\]
where the right group consists of homomorphisms of abelian varieties with coefficients in $\Lambda$. Precomposition by an endomorphism agrees with the usual action on homomorphisms.
\end{lemma}

\begin{proof}
Before projection, correspondences are divisor classes on $D\times D'$ with coefficients in $\Lambda$. The two degree-one projectors retain the quotient by the pullbacks from the two factors. Indeed subtracting the restrictions to the two axes, pulled back to the product, gives the representative trivial on the two axes. This is exactly the action of the projectors obtained by subtracting the origin and fundamental class projectors. Such normalized families of line bundles are identified by the Picard functor with pointed maps $D\to\Pic^0(D')$, hence with homomorphisms $D\to D'$ via $x\mapsto\OO_{D'}(x-0)$. Under this identification the projected graph of a homomorphism gives that homomorphism. This also proves compatibility with precomposition.

For a nonzero homomorphism $f$, its dual isogeny gives composite $[\deg f]$ with trace $-2\deg f$ on $h_1$. The trace is nonzero in $\Lambda$, even if $p=2$. Clearing denominators proves that no nonzero class is lost in the numerical quotient.
\end{proof}

Only degrees one and three of $h(A_j)$ occur in the calculation with $H$. In degree one the target is the sum of the two degree-one factors. The degree-three target is that same sum tensored with $L$. Lemma~\ref{lem:ell} and \eqref{eq:Hom} give, for both relevant indices, the module
\[
                       \OO'\oplus I^j[1/p].
\]
Writing $[I]$ also for the localized class, we conclude
\begin{equation}\label{eq:surface}
                       \Dets_E([A_j])=(1+t)j[I].
\end{equation}
If the starting curve of another such surface has a different quadratic endomorphism field, both numerical modules for that surface are zero. A nonzero homomorphism between the elliptic curves would be an isogeny, hence would identify the rational endomorphism algebras by conjugation.

\subsection{Conjugation and differentiation}
Relative Frobenius is a $p$-power isogeny and has inverse on degree-one motives given by the dual isogeny divided by its degree. Each elliptic factor is therefore isomorphic on degree-one motives to each of its Frobenius conjugates. These target isomorphisms induce $\OO'$-linear maps on the Hom groups since $\OO'$ acts through the fixed source. All summands of \eqref{eq:transfer} consequently give the same answer in \eqref{eq:surface}.

For a Laurent polynomial $f$ write $f'(1)$ for its ordinary formal derivative at one. Changing a representative modulo $s^m-1$ changes $f'(1)$ by a multiple of $m$. By Corollary~\ref{cor:choices} this change kills $[I]$. For each $Q\in\Z[t]$ we have proved
\begin{equation}\label{eq:derivative}
 \Dets_E\big((\Tr_{F/\F_p} Q(\Lef)\Phi(f))_\Omega\big)
              =NQ(t)(1+t) f'(1)[I].
\end{equation}
In particular the derivative is taken on the indexing group ring, where it is a convenient way to evaluate an additive functional. No product rule for a motivic measure with values in ideal classes is being assumed.

\section{Exact orders over the prime field}\label{sec:orders}

Fix a prime $\ell$, an integer $b\ge1$, and the intended order $h=\ell^b$. In this section $m$ will be either $h$ or $4h$. Choose the field $K$, the ideal $I$ of order $m$ and the torsion data as in Corollary~\ref{cor:choices} and Proposition~\ref{prop:aux}, in particular with $\ell\nmid N$. Write $P=P_{q,r}$ and abbreviate
\[
                 \Psi(v)=P(\Lef)\Phi(v)\qquad(v\in B_m).
\]
The map $\Psi$ is additive and kills every multiple of every $B_q^\epsilon B_r^\delta$. Over the prime field consider classes of the form
\[
                        z=\Tr_{F/\F_p}\Psi(v).
\]
Their extensions to algebraically closed fields are understood when applying a test. We keep the polynomial factor even when testing in a localization.

\subsection{Odd primary orders}
Take $m=h$ and
\[
                    v=(1-s)(1-qs)(1-rs).
\]
Since $(1-s)v=B_q^+B_r^+$, Proposition~\ref{prop:relation} gives
\[
                  \Psi(s^jv)=\Psi(s^{j+1}v)\quad(j\in\Z).
\]
All $m$ shifts therefore have the same value, whereas
\[
             (1+s+\cdots+s^{m-1})v=(1-s^m)(1-qs)(1-rs)=0.
\]
It follows that $h\Psi(v)=0$ in $R_F$ and $hz=0$ in $R_{\F_p}$. Using \eqref{eq:derivative} we find
\begin{equation}\label{eq:odd}
              \Dets_E(z)=-N(1-q)(1-r)P(t)(1+t)[I].
\end{equation}
The two primes are $-1$ modulo $\ell$, so the integer prefactor is prime to $\ell$. The coefficient at $t$ in $P(t)(1+t)$ is one by \eqref{eq:reciprocal}. Thus $[t]\Dets_E(z)$ has order $h$.

\subsection{The prime two}
For odd $q,r$ the derivative from the preceding argument contains both even factors $1-q$ and $1-r$. Their valuations depend on the primes. To have a fixed loss of two powers of two, we use the two orientations independently at each prime.

Take $h=2^b$ and $m=4h$. In $B_m$ one has
\begin{equation}\label{eq:two}
           B_q^+ +s^3 B_q^- = 1-s-s^2+s^3=(1-s)(1-s^2).
\end{equation}
Indeed $s^3 B_q^-=s^3-(q+1)s^2+qs$. This is the identity of \cite[Lemma 3.1]{BL}. Multiply \eqref{eq:two} by its counterpart at $r$ and then by $(1+s)^2$. With $w=s^2-1$ it follows that
\[
                    \Psi(f w^4)=0\qquad(f\in B_m).
\]
Each of the four terms in the expanded expression is killed by a separate choice of orientations in Proposition~\ref{prop:relation}. In particular this step requires a common field of definition for all four actions.

We have $(1+w)^{2h}=s^{4h}=1$. Put
\[
                      v=\sum_{a=1}^3
                               \frac{\binom{2h}{a}}{h}w^a .
\]
The coefficients are integers. For $1\le a\le3$ one has
\[
 \ord_2\binom{2h}{a}
   =\ord_2(2h)-\ord_2(a)+\ord_2\binom{2h-1}{a-1}\ \ge b.
\]
Consequently $hv$ is the difference between the zero element $(1+w)^{2h}-1$ and a multiple of $w^4$. Hence $h\Psi(v)=0$. The division by $h$ here is a divisibility assertion about integer coefficients made before applying $\Psi$.

Only the term $2w$ contributes to $v'(1)$, giving $v'(1)=4$. Formula~\eqref{eq:derivative} becomes
\begin{equation}\label{eq:dyadic}
                    \Dets_E(z)=4N P(t)(1+t)[I].
\end{equation}
As $N$ is odd and $[I]$ has order $4h$ after localization, the coefficient at $t$ has exact order $h$. This proves the desired bound without any restriction on $p$.

\begin{example}
For the first dyadic case $h=2$, the cycle of surfaces has length eight. In the indexing group ring one uses
\[
            v=2w+3w^2+2w^3,\qquad
            2v=(1+w)^4-1-w^4=-w^4 .
\]
The relation on translations kills the right side. The derivative is four, so after the odd-degree transfer the coefficient of $t$ is the nonzero order-two class $4[I]$. In characteristic two the module $\Hom_{\num}$ in this example admits division by two. Its determinant is still taken in the group of ideal classes of $\OO[1/2]$, in which precisely the subgroup from the two primes above two was removed in Corollary~\ref{cor:choices}.
\end{example}

\subsection{A form suited to products}
Combining the two arguments gives the following useful package of properties.
\begin{proposition}\label{prop:primary}
For every prime power $h=\ell^b>1$ there exists $z\in R_{\F_p}$ killed by $h$, with a presentation
\[
                 z=P(\Lef)\sum_j a_j[W_j],\qquad a_j\in\Z,
\]
where $W_j$ are smooth projective schemes of pure dimension two over $\F_p$. There are data $E,\OO'$ as above and $\eta\in\Pic(\OO')$ of order $h$ such that
\[
                      \Dets_E(z)=P(t)(1+t)\eta .
\]
The formula holds over every algebraically closed extension. The test from an ordinary curve with different quadratic endomorphism field vanishes on $z$. The fields may be chosen outside any fixed finite set.
\end{proposition}

\begin{proof}
Take the schemes $A_j$ by composition over the finite separable field extension. They are smooth projective over $\F_p$ because both structure morphisms are smooth and projective, and the second has relative dimension zero. The order and test statements are \eqref{eq:odd}, \eqref{eq:dyadic} and the separation following \eqref{eq:surface}. The last assertion follows from Corollary~\ref{cor:choices}.
\end{proof}

For use with many orders at once we record an elementary observation on products in any commutative ring. Take an arbitrary family $z_\alpha$ with
\[
         \ell_\alpha^{2b_\alpha} z_\alpha=0,\qquad
         y_\alpha=\ell_\alpha^{b_\alpha}z_\alpha .
\]
Then all $y_\alpha y_\beta$ vanish. For distinct primes the product is killed by two relatively prime integers. For the same prime, suppose $b_\alpha\le b_\beta$. Then the coefficient $\ell_\alpha^{b_\alpha+b_\beta}$ in the product already annihilates $z_\alpha$. This argument includes $\alpha=\beta$. It is stable under arbitrary further multiplication of the individual $y_\alpha$ by ring elements.

Applying this observation to Proposition~\ref{prop:primary} with input order $\ell^{2b}$ leaves an element of order exactly $\ell^b$. Indeed the coefficient class in its test is then $\ell^b\eta$, of that order. We can use distinct quadratic fields for countably many such choices by recursion. The next section addresses the need for more indices when $k$ is uncountable.

\section{Separation by a variable elliptic factor}\label{sec:labels}

Let $k$ now be uncountable. Choose a transcendence basis $(u_i)_{i\in J}$ of $k$ over $\F_p$. Its cardinality is $|k|$, since the algebraic closure of a field of rational functions in $\mu$ indeterminates over $\F_p$ has cardinality $\max(\mu,\aleph_0)$. For each $i$ take an elliptic curve $C_i$ over $\F_p(u_i)$ with $j$-invariant $u_i$. For instance, for $u=u_i$ one can take
\[
        y^2+xy=x^3-\frac{36}{u-1728}x-\frac1{u-1728}.
\]
The standard formulas give $c_4=u/(u-1728)$ and discriminant $u^2/(u-1728)^3$, which also verify the assertion in characteristics two and three.

The role of $[C_i]$ will be to give many independent multiples of each class from a finite field. Write
\[
             V_i=h_1(C_i),\qquad T_i=H V_i,\qquad H=h_1(E)
\]
for a fixed ordinary curve $E$ as before. The action of $\OO'$ on $T_i$ is through the first factor. We verify \eqref{eq:zero} and calculate the determinant of the numerical Hom modules for this source. The integral calculation is needed even if the labels are introduced solely to separate classes at a single prime.

\subsection{Choice of constants}
Take any algebraically closed extension $\Omega$ of $k$. Extend the given transcendence basis to a transcendence basis $\mathcal B$ of $\Omega$ over $\F_p$. For fixed $i$ let $B$ be the relative algebraic closure of $\F_p(\mathcal B\setminus\{u_i\})$ in $\Omega$. It is algebraically closed. The field $\Omega$ is algebraic over $B(u_i)$, and the data from finite fields, together with all $C_j$ for $j\ne i$, are defined over $B$.

For every finite extension $F'/B(u_i)$ inside $\Omega$ and every prime $\la\ne p$, the Galois action on the rational Tate module of $C_i$ is Zariski dense in $\SL_2$ over $\Q_\la$. Indeed Poonen \cite[Theorem 1.4]{Poonen} applies over the field of constants $B$, since $u_i$ is transcendental over it. The intersection of the adelic image with the group in that theorem has finite index in that group. Projecting to the $\la$-factor gives a subgroup of finite index in $\SL_2(\Z_\la)$. The determinant is trivial since $B$ contains all the prime-to-$p$ roots of unity. For density, the intersections with the upper and lower unipotent subgroups contain infinitely many parameters. Their Zariski closures therefore contain the two full one-parameter groups, which generate $\SL_2$.

All uses of this statement concern finitely many correspondences at a time. Representatives of their cycle classes and the varieties and projectors involved are defined over some such $F'$, since they involve only finitely many elements of $\Omega$. After enlarging $F'$ as necessary, their actions on realizations commute with its Galois group. This argument applies also if $\Omega$ is much larger than an algebraic closure of the original $k$.

\begin{lemma}\label{lem:constant}
If $C$ is defined over $B$, then $\Hom_{\num}(T_i L^a,C)=0$ for all $a\in\Z$. For every effective Chow motive $C$ over $\Omega$ one has $\Hom_{\num}(T_i L^{-1},C)=0$.
\end{lemma}

\begin{proof}
Over the chosen field of definition, the realization of $T_i L^a$ is a sum of copies of the standard representation of the dense group, since $E$ and the Tate factors are constant. The realization of a constant target is trivial as a representation. Thus every realized map to it vanishes. If $C$ is effective, only degree zero of $C$ could contribute to the second assertion. For a smooth projective variety this degree is spanned by the geometric connected components and becomes a trivial representation after a finite extension. The same holds for sums and direct summands. Enlarging the field of definition keeps the density assertion, so the same argument applies. Zero realization implies numerical vanishing.
\end{proof}

In particular $\Dets_{T_i}$ of Proposition~\ref{prop:degrees} is defined on the whole ring, has no negative terms before localization, and vanishes on every surface from a finite field multiplied by $[C_j]$ for $j\ne i$.

\subsection{The integral calculation}
To distinguish different quadratic fields even for a fixed label, and to recover the correct order, we need more than the vanishing in Lemma~\ref{lem:constant}.

\begin{proposition}\label{prop:tensor}
For every elliptic curve $D$ over $B$, tensoring with the identity of $V_i$ induces an isomorphism of $\OO'$-modules
\[
  \Hom(E,D)\otimes\Lambda
       \xrightarrow{\ \sim\ }
  \Hom_{\num}(H V_i,h_1(D)V_i).
\]
\end{proposition}

\begin{proof}
Let $g$ be an integral Chow correspondence with coefficients in $\Lambda$ between the indicated objects. For every $\la\ne p$, set
\[
  U_\la=T_\la(E)\otimes\Q_\la,\quad
  U'_\la=T_\la(D)\otimes\Q_\la,\quad
  W_\la=T_\la(C_i)\otimes\Q_\la ,
\]
where $T_\la$ denotes the integral Tate module. The degree-one homological realizations are these spaces. Density and the scalar centralizer of the standard representation give
\[
                  g_\la=f_\la\otimes\id_{W_\la}
             \quad\text{on }U_\la\otimes W_\la
\]
for some rational $\la$-adic linear map $f_\la:U_\la\to U'_\la$. Indeed, in bases for the trivial factors each matrix entry must commute with both unipotent subgroups.

There is a single rational homomorphism accounting for all the $f_\la$. Take the partial categorical trace of $g$ over $V_i$ and multiply by $-1/2$. Concretely the partial trace contracts the last factor of $g\otimes\id_{V_i^\vee}$ by the coevaluation, symmetry and evaluation maps for $V_i$. This gives a map $H\to h_1(D)$ with rational coefficients, hence a rational homomorphism $f$ by Lemma~\ref{lem:ell}. Its realization is $f_\la$ since the graded trace of the identity of $V_i$ is $-2$. Thus $g=f\otimes\id_{V_i}$ numerically with rational coefficients. At this point an integral denominator at two would affect the conclusion.

Fix $\la\ne p$. The cycle action of $g$ preserves the integral Tate lattices in the indicated tensor products. To see this, the integral $\la$-adic homology of each elliptic curve is free in all degrees. The K\"unneth decomposition for the products has no torsion term, and the degree-one projectors for both curves are integral. On the whole product the action is given by pullback, the integral cycle class and proper pushforward, with denominators powers of $p$ invertible at $\la$. Restriction to the projected direct summands therefore preserves
\[
                T_\la(E)\otimes_{\Z_\la} T_\la(C_i)
        \longrightarrow T_\la(D)\otimes_{\Z_\la}T_\la(C_i).
\]
Testing on a basis vector of $T_\la(C_i)$ and applying the dual coordinate functional shows that $f_\la$ carries $T_\la(E)$ into $T_\la(D)$.

Write $f=f_0/a$ with $a>0$ minimal and $f_0$ an ordinary homomorphism. If $\la\mid a$ and $\la\ne p$, the induced map of $f_0$ is zero modulo $\la$ on Tate modules. Thus $f_0$ kills $E[\la]$, a finite étale group scheme, and factors through its quotient $[\la]:E\to E$. This contradicts minimality of $a$. It follows that $f\in\Hom(E,D)\otimes\Lambda$, including at $\la=2$ when $p$ is odd.

The numerical equality now holds over $\Lambda$, since the pairing takes values in $\Lambda\subset\Q$. Conversely every such $f$ defines a tensor correspondence. A nonzero one after clearing denominators pairs with the tensor of its dual isogeny and the identity, with trace $(-2\deg f_0)(-2)\ne0$ for the cleared map. This proves injectivity. The map is $\OO'$-linear by precomposition.
\end{proof}

\subsection{The label test}
For a surface $A_j=E\times E_{I^j}$ consider the decomposition of $h(A_j)h(C_i)$ obtained from the three projectors on each curve. Terms without $V_i$ are constant and contribute zero by Lemma~\ref{lem:constant}. A term with $V_i$ can have the even degree $2+2a$ only when exactly one of the two factors from $A_j$ is in degree one. The other is $\one$ or $L$. Thus $a=0$ or $1$, and at either index Proposition~\ref{prop:tensor} gives the module $\OO'\oplus I^j[1/p]$. We obtain
\begin{equation}\label{eq:label}
                 \Dets_{T_i}([A_j\times C_i])=(1+t)j[I].
\end{equation}
If the two elliptic curves in the surface instead come from a different quadratic endomorphism field then the two ordinary Hom groups vanish. Thus the test separates the quadratic fields as well as the labels.

Conjugate surfaces in a transferred class still give the same formula, since the conjugation is only on the two factors of the surface. The curve $C_i$ was multiplied in over $k$ after transfer. It follows that for each $z$ in Proposition~\ref{prop:primary},
\[
              \Dets_{T_i}(z_k[C_i])=P(t)(1+t)\eta .
\]
This equality is valid after extension to every $\Omega$ under consideration. In particular no specialization of the variable $u_i$ is needed, which would have risked identifying two of the labels.

\section{Rational representatives and the affine-line layers}\label{sec:blowups}

We assemble the primary constructions, taking care of independence under the changes needed to realize a class as a single difference. For $d\ge2$ and $\ell\mid d$ prime put
\[
                   b(d,\ell)=\ord_\ell(d),\qquad
                   h(d,\ell)=\ell^{b(d,\ell)} .
\]
Let $J$ have cardinality $\kappa_k$, using the transcendence basis indices of Section~\ref{sec:labels} if $k$ is uncountable.

\subsection{An indexed family with separate tests}
For countable $k$ choose distinct quadratic fields for all triples $(d,i,\ell)$ with $i\in J$ and $\ell\mid d$. Apply Proposition~\ref{prop:primary} with order $h(d,\ell)^2$ and multiply the resulting class by $h(d,\ell)$. Extend from $\F_p$ to $k$. For uncountable $k$ choose distinct quadratic fields just for the pairs $(d,\ell)$. Make the same construction over $\F_p$ and, on extension to $k$, multiply by $[C_i]$ for each $i\in J$. Denote the resulting classes in either case by $y_{d,i,\ell}$.

For a triple $\alpha=(d,i,\ell)$ write $h_\alpha=h(d,\ell)$, and denote its polynomial by $P_\alpha$. We have proved all of the following.
\begin{enumerate}
\item $h_\alpha y_\alpha=0$ and $y_\alpha y_\beta=0$ for all pairs, by the product observation in Section~\ref{sec:orders}.
\item $y_\alpha=P_\alpha(\Lef)\sum_s a_s[W_s]$ with integral $a_s$ and smooth projective $W_s$ of a common pure dimension $e$, equal to two or three.
\item After extension to any algebraically closed $\Omega$ over $k$, there is a test $D_\alpha$ satisfying Proposition~\ref{prop:degrees}, into the group with coefficients in the corresponding $\Pic(\OO')$, such that
\begin{equation}\label{eq:separate}
           D_\alpha(y_\beta)=
     \begin{cases}
           P_\alpha(t)(1+t)\eta_\alpha & \beta=\alpha,\\
           0 & \beta\ne\alpha,
     \end{cases}
\end{equation}
where $\eta_\alpha$ has order $h_\alpha$.
\end{enumerate}
Here $D_\alpha$ is $\Dets_E$ for countable $k$ and $\Dets_{T_i}$ otherwise. The class $\eta_\alpha$ is the multiple by $h_\alpha$ of the class of order $h_\alpha^2$ in Proposition~\ref{prop:primary}. We suppress the map to $\Omega$ in this notation. It is important that the index set for choosing quadratic fields is countable in both cases.

\subsection{An integral basis for reciprocal polynomials}
For $j\ge0$ put $p_j(t)=1+t+\cdots+t^j$, so that $p_j(\Lef)=[\PP^j]$. Say that $Q(t)\in\Z[t]$ is reciprocal in width $a$ if $t^aQ(1/t)=Q(t)$, allowing vanishing extreme coefficients.

\begin{lemma}\label{lem:basis}
The free abelian group of reciprocal polynomials in width $a\ge0$ has basis
\[
                 p_j(t)p_{a-j}(t),\qquad 0\le j\le\lfloor a/2\rfloor.
\]
\end{lemma}

\begin{proof}
The product at $j=0$ is $p_a$. For $1\le j\le\lfloor a/2\rfloor$ the difference between the product at $j$ and its predecessor is
\[
              p_jp_{a-j}-p_{j-1}p_{a-j+1}=t^j p_{a-2j}.
\]
These differences, together with $p_a$, are reciprocal and have successive lowest exponents $0,1,\ldots,\lfloor a/2\rfloor$, with coefficient one there. The coefficients up to $\lfloor a/2\rfloor$ determine a reciprocal polynomial and may be chosen freely. The matrix on these coefficients is triangular with diagonal entries one. Reversing the difference operation is integral as well.
\end{proof}

For each $\alpha$, the polynomial $P_\alpha(t)/t$ is reciprocal in width $a_\alpha-2$ by \eqref{eq:reciprocal}, where $a_\alpha=2q(q+1)r(r+1)$ for its two primes. Expand it using Lemma~\ref{lem:basis}. For each term in the resulting expression for $y_\alpha$, the factor after extracting $\Lef$ is a signed multiple of the class of a product
\[
                 W_s\times\PP^j\times\PP^{a_\alpha-2-j}.
\]
Taking separate disjoint unions with the indicated multiplicities on the positive and negative sides gives smooth projective schemes $Z_\alpha^+$ and $Z_\alpha^-$ such that
\begin{equation}\label{eq:centers}
     y_\alpha=\Lef([Z_\alpha^+]-[Z_\alpha^-]),\qquad
                       d_\alpha=e+a_\alpha-2
\end{equation}
is the common dimension of their nonempty components. In particular this step has realized every coefficient by actual components of the same dimension. The use of schemes obtained by composition with a finite separable extension causes no difficulty. Their components over an algebraic closure are smooth and of the stated dimension.

\subsection{One blowup on each side}
Fix $d,i$. In this paragraph $\alpha$ ranges over its finitely many prime divisors, with the other two indices fixed. Put $D=\max_\alpha d_\alpha$. Multiply both centers in \eqref{eq:centers} by $\PP^{D-d_\alpha}$. Take disjoint unions over $\alpha$ on each side and include a common $\PP^D$ on both sides. This gives nonempty smooth projective schemes $Z^+,Z^-$ of pure dimension $D$, with
\[
     \Lef([Z^+]-[Z^-])=
                \sum_\alpha p_{D-d_\alpha}(\Lef)y_\alpha .
\]
Finite disjoint unions are projective, for example by placing given projective embeddings in disjoint coordinate subspaces. Thus both centers admit closed immersions over $k$ into a common projective space $\PP^M$, where we may increase $M$ until $c=M-D\ge2$. This construction works over a finite field without a choice of general position.

Let
\[
       V^\pm_{d,i}=\operatorname{Bl}_{Z^\pm}\PP^M,\qquad
                   x_{d,i}=[V^+_{d,i}]-[V^-_{d,i}].
\]
The immersions are regular since both ambient scheme and centers are smooth. The blowups are smooth and projective, and contain dense opens of $\PP^M$. These properties also hold after extension to an algebraic closure. More explicitly, the exceptional divisor is the projective bundle of the normal bundle and has pure dimension $M-1$. Every component of the smooth blowup has dimension $M$, as one sees in local coordinates for a smooth center. Hence the geometrically integral open complement is dense after base change. This gives smooth projective geometrically integral $k$-rational varieties of dimension $M$.

The exceptional divisor formula \cite[Chapter 5]{Fulton} gives
\[
 [\operatorname{Bl}_{Z^\pm}\PP^M]=[\PP^M]+(p_{c-1}(\Lef)-1)[Z^\pm].
\]
Subtracting and using $p_{c-1}-1=t p_{c-2}$ yields
\begin{equation}\label{eq:blowup}
        x_{d,i}=p_{c-2}(\Lef)\sum_{\ell\mid d}
                           p_{D-d_\alpha}(\Lef)y_\alpha .
\end{equation}
Here and below sums over $\ell\mid d$ are over prime divisors. The extra polynomial factors have constant and leading coefficients one. In particular $x_{d,i}\in(\Lef)$, all products $x_{d,i}x_{d',i'}$ vanish, and $d x_{d,i}=0$.

\subsection{Two extreme coefficients}
For $\alpha=(d,i,\ell)$, equations \eqref{eq:separate} and \eqref{eq:blowup} give
\begin{equation}\label{eq:extremes}
\begin{split}
       D_\alpha(x_{d,i})&=Q_\alpha(t)\eta_\alpha,\\
       Q_\alpha(t)&=p_{c-2}(t)p_{D-d_\alpha}(t) P_\alpha(t)(1+t).
\end{split}
\end{equation}
The polynomial is monic with $Q_\alpha(0)=0$ and $[t]Q_\alpha=1$. The test vanishes on every other pair $(d',i')$. Thus a single coefficient, that at $t$, already shows that the order of $x_{d,i}$ is divisible by each $h(d,\ell)$, proving equality with $d$.

We use the following elementary property of the highest coefficient. If $\eta$ in an abelian group has order $h$ and $Q$ is monic integral, then
\[
      F(t)Q(t)\eta=0,\quad F(t)\in\Z((\ttt))
                  \quad\Longrightarrow\quad F(t)\in h\Z((\ttt)).
\]
Indeed if the reduction modulo $h$ of $F$ is nonzero it has a largest exponent with nonzero coefficient. On multiplying by $Q$ the corresponding highest term survives. This argument requires neither a field of scalars nor the invertibility of arbitrary nonzero polynomials modulo $h$.

\begin{proof}[Proof of Theorem~\ref{th:main}]
The assertions about the representatives and products were proved above. Suppose a finite sum $\sum_{d,i} F_{d,i}(t)x_{d,i}$ for Laurent polynomials with integer coefficients vanishes in $C_k$. Pass to $C_\Omega$, which is allowed because base change does not increase virtual dimension. Applying each $D_\alpha$ and using \eqref{eq:extremes} shows that all coefficients of $F_{d,i}$ are divisible by $h(d,\ell)$ for every $\ell\mid d$. Hence each $F_{d,i}$ is zero modulo $d$. This proves the indicated injection into $C_k$. Since the map factors through $M_k$ and $S_k$, the injections there follow. Restricting the scalars to polynomials gives the assertion in $R_k$.

For the quotient $(\Lef^j)/(\Lef^{j+1})$ suppose a finite sum
\[
                 \sum_{d,i} b_{d,i}\Lef^{j-1}x_{d,i}
                           \ \in\ (\Lef^{j+1})
\]
with $b_{d,i}\in\Z$ is given. It belongs to $(\Lef^j)$ since all the generators belong to $(\Lef)$. The coefficient $[t^j]D_\alpha$ vanishes on the right ideal by Lemma~\ref{lem:filtration}. On the left it is $b_{d,i}\eta_\alpha$ by the lowest coefficient in \eqref{eq:extremes}. Again all the prime powers dividing $d$ force $d\mid b_{d,i}$.

For any extension of $k$ take $\Omega$ to be an algebraic closure of that extension. All calculations of the tests hold there, including the choice of constants in Section~\ref{sec:labels}. The upper bounds are identities already over $k$. This proves persistence, with the representatives themselves base changed.
\end{proof}

\section{Infinite sums of increasing codimension}\label{sec:completion}

The order bounds and tests proved above work with the original scissor relations. We now use completeness to increase the cardinality of the family and to obtain infinite additive order. The difference between bounded and unbounded orders of the terms becomes essential here.

\subsection{A family of convergent sums}
Set $\kappa=\kappa_k$. Write $m_{d,i}=\dim V^+_{d,i}=\dim V^-_{d,i}$ and normalize by
\[
                          u_{d,i}=\Lef^{-m_{d,i}}x_{d,i}.
\]
Then $u_{d,i}\in\cdim_0 M_k$ for all $d,i$. Although the dimensions of the representatives need not be bounded, a sum of the form
\[
                        \sum_{n\ge1}\Lef^{-n}u_{d_n,i_n}
\]
always converges in $C_k$, because its $n$th term has virtual dimension at most $-n$. Let $\mathfrak a$ be the closure in $C_k$ of the ideal generated by the images of all $x_{d,i}$. The ideal before closure has zero products by Theorem~\ref{th:main}. By continuity of multiplication so does $\mathfrak a$, which also contains every displayed sum.

For the index set, choose an alphabet $\mathcal A$ of cardinality $\kappa$. The set of nonempty finite strings in $\mathcal A$ has cardinality $\kappa$. Choose an injection
\[
        \{0,2,3,\ldots\}\times
               \coprod_{n\ge1}\mathcal A^n\longrightarrow J,
                    \qquad (d,\sigma)\longmapsto i(d,\sigma).
\]
Here the value $0$ of the first index indicates an unbounded sequence of orders. For each infinite sequence $\gamma\in\mathcal A^{\mathbb N}$ let $\gamma|n$ be its initial string of length $n$. Define elements of $\mathfrak a$ by
\begin{align*}
    Y_{d,\gamma}
      &=\sum_{n\ge1}\Lef^{-n}u_{d,i(d,\gamma|n)}
                      &&(d\ge2),\\
    Y_{0,\gamma}
      &=\sum_{n\ge1}\Lef^{-n}u_{2^n,i(0,\gamma|n)} .
\end{align*}
For $d\ge2$ each partial sum for $Y_{d,\gamma}$ is killed by $d$, hence so is its limit. The purpose of the separate index at zero is to avoid any overlap between these sums and those with orders $2^n$.

\begin{proof}[Proof of Theorem~\ref{th:completion}]
Consider a finite relation with distinct pairs $(d,\gamma)$,
\[
                    \sum_{d,\gamma} F_{d,\gamma}(t)Y_{d,\gamma}=0,
                    \qquad F_{d,\gamma}\in\Z((\ttt)).
\]
For torsion summands one may lift the coefficients of a Laurent series modulo $d$ individually, since the upper bound on exponents is unchanged. Fix a pair occurring in the sum. For all sufficiently large $n$ its string of length $n$ differs from the corresponding strings for all other sequences with the same $d$ in this finite relation. Its index $i=i(d,\gamma|n)$ therefore occurs at precisely one term of one series in the relation. Strings of other lengths have different indices, as do strings used for other first indices.

Put $e=d$ if $d\ge2$ and $e=2^n$ if $d=0$. Apply the test for $\alpha=(e,i,\ell)$, where $\ell$ is any prime divisor of $e$, after extending the base field to $\Omega$. By continuity of $D_\alpha$ and \eqref{eq:extremes} the result is
\[
           F_{d,\gamma}(t)t^{-n-m_{e,i}}Q_\alpha(t)\eta_\alpha=0 .
\]
The coefficient argument of Section~\ref{sec:blowups} shows that $F_{d,\gamma}$ is divisible coefficientwise by every primary part of $e$. When $d\ge2$ this proves the required divisibility by $d$. When $d=0$ it gives divisibility by $2^n$ for every sufficiently large $n$, forcing each integral coefficient to vanish. Thus the indicated map of modules is injective. The number of choices of $\gamma$ is $\kappa^{\aleph_0}$.

For the upper bounds, there are at most $\kappa$ finite presentations of affine $k$-schemes of finite type up to isomorphism. A separated variety of finite type is described by finitely many such presentations and finite gluing data, expressed on finite principal open covers of the overlaps. This still gives at most $\kappa$ possibilities. Hence $R_k$, its quotients and the indicated localizations have cardinality at most $\kappa$. A countable sequence in $M_k$ gives at most $\kappa^{\aleph_0}$ possibilities for its limit. These bounds agree with the constructed families.
\end{proof}

\begin{corollary}\label{cor:rational}
The ring $C_k\otimes_\Z\Q$ is nonreduced. More precisely the kernel of the natural comparison
\[
       C_k\otimes_\Z\Q \longrightarrow
                 \widehat{M_k\otimes_\Z\Q}
\]
contains a square-zero subspace of dimension $\kappa_k^{\aleph_0}$ over $\Q$. The completion on the right uses the images of $\cdim_a M_k\otimes_\Z\Q$.
\end{corollary}

\begin{proof}
The map from $M_k$ to the completion on the right is continuous and therefore extends to $C_k$. Its target is a rational vector space, so this extension factors through the displayed map. Every partial sum defining $Y_{0,\gamma}$ is a torsion element in $M_k$, hence maps to zero. Continuity kills its limit. On the other hand the $Y_{0,\gamma}$ generate a free abelian group of the indicated rank inside $\mathfrak a$ by Theorem~\ref{th:completion}. Rationalization preserves its injection and all zero products.
\end{proof}

Thus even the infinite-order examples constructed here depend on keeping integral coefficients through completion. The classes of fixed order are already detected in the ordinary ring, while the infinite-order examples use the lack of a common annihilating integer for their terms. The method makes no assertion of infinite additive order for any one of the rational differences in Theorem~\ref{th:main}.

\end{document}